\documentclass[11pt,a4paper]{article}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=29mm]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Siyuan Li},pdftitle={Metric Markov cotype two of subspaces of l1}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\title{Metric Markov cotype two of subspaces of $\ell_1$}
\author{Siyuan Li}
\date{}
\begin{document}
\maketitle
\vspace{-2em}
\begin{abstract}
For every integer $k\ge240$ we construct a real subspace of $\ell_1$ of
dimension $21\cdot 41^{2k}$ whose metric Markov cotype two constant is
at least $\sqrt{k}/720$. This gives an affirmative answer to Question~1.16
of Mendel and Naor. A reversible walk records signed crossings of expander
edges in a finite box. Averaging an arbitrary approximation over this box
produces a map on the expander whose separation is forced by a flow identity.
\end{abstract}

\section{The assertion}

We use the metric Markov cotype inequality of Mendel and Naor
\cite[Definition~1.2, equation~(2)]{MN}. For a real normed space $X$
let $N_2(X)$ be the infimum of the positive constants $C$ with the
following property. Given any finite set $\Omega$ with probability vector
$\pi$, any stochastic matrix $A$ satisfying $\pi_i A_{ij}=\pi_j A_{ji}$
for all $i,j\in\Omega$, any positive integer $t$, and any
$(x_i)_{i\in\Omega}$ in $X$, there exist $(y_i)_{i\in\Omega}$ in $X$ with
\begin{equation}\label{eq:def}
\begin{split}
\sum_i \pi_i\norm{x_i-y_i}^2
 + t\sum_{i,j}\pi_i A_{ij}\norm{y_i-y_j}^2
 \le \frac{C^2}{t}\sum_{s=1}^t\sum_{i,j}\pi_i(A^s)_{ij}\norm{x_i-x_j}^2.
\end{split}
\end{equation}
Mendel and Naor \cite[equation~(10) and Question~1.16]{MN} obtained
examples of $n$-dimensional subspaces of $\ell_1$ with a lower bound of
order $(\log n)^{1/4}$ and asked whether the upper bound of order
$\sqrt{\log n}$ can be attained. We prove the following result.
All logarithms are natural.

\begin{theorem}\label{thm:main}
For each integer $k\ge240$ there exists a real linear subspace $X$ of
$\ell_1$ of dimension $n=21\cdot41^{2k}$ such that
\[
 N_2(X)\ge\frac{\sqrt{k}}{720}
 \ge \frac{\sqrt{\log n}}{720\sqrt{\log21+2\log41}}.
\]
\end{theorem}

The idea is to use the graph of a linear boundary operator. The walk
changes an edge flow by one unit at each accepted step while moving a
unit point mass between adjacent vertices. These two changes have the
same boundary data. We charge only $1/k$ for each unit of edge flow.
Over $k$ steps the flow cost stays bounded, as does the cost of the
net change in the point mass. The linear constraint then makes every
approximation account for the full point mass, either through the
error in the flow or through the remaining vertex coordinates.

\section{The graph}

Fix $k\ge240$, set $N=41^{2k}$, let $V$ be a set of $N$ vertices and
put $D=20$. We use $[D]=\{1,\ldots,D\}$.

\begin{lemma}\label{lem:expand}
There are permutations $\sigma_1,\ldots,\sigma_D$ of $V$ such that
for every $S\subset V$ with $1\le |S|\le N/2$,
\begin{equation}\label{eq:expand}
 \#\{(i,h)\in S\times[D]:\sigma_h(i)\notin S\}\ge |S|.
\end{equation}
\end{lemma}
\begin{proof}
Choose all $D$ permutations independently and uniformly. Fix $S$ of
size $a$. If \eqref{eq:expand} fails, some $19a$ of the $20a$ pairs
$(i,h)\in S\times[D]$ have $\sigma_h(i)\in S$. For a prescribed choice
of $19a$ pairs this has probability at most $(a/N)^{19a}$. Indeed, for
one permutation, requiring $r$ prescribed distinct arguments to have
images in $S$ has probability
$\prod_{j=0}^{r-1}(a-j)/(N-j)\le (a/N)^r$, and we use independence
across permutations. By the union bound the probability of any failure is at most
\[
 \sum_{a=1}^{\lfloor N/2\rfloor}\binom Na\binom{20a}a(a/N)^{19a}
 \le \sum_{a=1}^{\lfloor N/2\rfloor}\big[180(a/N)^{18}\big]^a
 \le\sum_{a=1}^\infty 4^{-a}<1.
\]
Here $\binom ma\le(3m/a)^a$ follows from the term of degree $a$ in
the binomial expansion of $(1+a/m)^m\le e^a$.
\end{proof}

Fix such permutations. Let $E=V\times[D]$ be the set of labelled
edges, with $e=(i,h)$ directed from $i$ to $j=\sigma_h(i)$. This
allows loops and parallel edges. Write $\E_e$ for the uniform average
over $E$, with endpoints denoted by $i,j$. Write $\E_{i,j}$ for the
average over independent uniform vertices.

\begin{lemma}\label{lem:poi}
For every map $U$ from $V$ into a finite-dimensional coordinate
$\ell_1$ space,
\begin{equation}\label{eq:poi}
 \E_{i,j}\norm{U_i-U_j}_1\le20\E_e\norm{U_i-U_j}_1.
\end{equation}
For the undirected graph distance $d$ (allowing travel in either direction),
\begin{equation}\label{eq:far}
 \Pr_{i,j}[d(i,j)\ge k]\ge 1/2.
\end{equation}
\end{lemma}
\begin{proof}
For an indicator of a set $S$ of size $a\le N/2$, the left side in
\eqref{eq:poi} is $2a(N-a)/N^2\le 2a/N$. There are equally many
directed edges entering and leaving $S$, so \eqref{eq:expand} gives an
edge average at least $2a/(20N)$. Taking complements covers all sets.
A scalar map is a constant plus a nonnegative linear combination of
nested upper-level indicators with coefficients the gaps between
successive distinct values. The same linear combination gives its
absolute differences from those of the indicators, since for any two
points the indicator differences all have the same weak sign. Summing
over the coordinates proves \eqref{eq:poi}.

The graph is connected by \eqref{eq:expand}, applied to a smallest
component if disconnected. Each vertex has at most $40$ neighbours.
From a fixed vertex at most $41^{k-1}$ vertices are at distance less
than $k$, by allowing stays in walks of length $k-1$.
This proves \eqref{eq:far}.
\end{proof}

\section{Recording the flow}

Write $\delta_i$ and $\mathbf e_e$ for the coordinate vectors in
$\R^V$ and $\R^E$. The linear boundary operator
$\partial:\R^E\to\R^V$ is defined by
$\partial\mathbf e_e=\delta_j-\delta_i$.
Equip
\[
 H=\R^E\oplus\R^V\oplus\R^V
\]
with the sum of the coordinate $\ell_1$ norms. Define
\[
 X=\{(a,s,k\partial a+s):a\in\R^E,\ s\in\R^V\}\subset H.
\]
The first two blocks give a linear bijection onto $\R^E\oplus\R^V$,
so $\dim X=21N$. Identifying $H$ with a coordinate subspace of
$\ell_1$ preserves the norm.

Put $L=k^2$ and $B=\{0,1,\ldots,L-1\}^E$. Give $\Omega=V\times B$
the uniform probability measure. At $(i,b)$ there are $2D$ equally
likely instructions, one forward and one backward for each permutation.
A forward instruction $h$ uses $e=(i,h)$ and proposes the move to
$(\sigma_h(i),b+\mathbf e_e)$. A backward instruction $h$ uses
$e=(\sigma_h^{-1}(i),h)$ and proposes the move to
$(\sigma_h^{-1}(i),b-\mathbf e_e)$. If the proposed box coordinate lies
outside $B$, stay at the original state. Each accepted forward move is
matched by a reverse backward move with the same probability. Thus the
transition matrix $A$ is symmetric, stochastic and reversible for the
uniform measure.

At state $\omega=(i,b)$ take
\[
 x_\omega=(b/k,\ \delta_i-\partial b,\ \delta_i)\in X.
\]
Its second block is unchanged along every transition. Its first block
changes in $\ell_1$ norm by at most $1/k$ per step, and the third block
has diameter at most $2$. Thus every walk of length $s\le k$ has
endpoint distance at most $3$. In \eqref{eq:def} with $t=k$, the
right-hand side is at most $9C^2$.

\section{The cost of every approximation}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
For arbitrary $y_\omega\in X$ define
\[
 R^2=\E_\omega\norm{x_\omega-y_\omega}_1^2+
 k\E_{\omega\to\omega'}\norm{y_\omega-y_{\omega'}}_1^2,
\]
where the transition starts in stationarity and $R\ge0$. Superscripts
denote the three blocks of $H$. Form the vectors
\[
 u_\omega=(x^1_\omega-y^1_\omega,\ x^2_\omega-y^2_\omega,\ y^3_\omega)
 \in H,\qquad U_i=\E_{b\in B}u_{(i,b)}.
\]
The defining constraint for $X$ gives $k\partial u_\omega^1+u_\omega^2+
u_\omega^3=\delta_i$ for every $\omega=(i,b)$. Hence
\begin{equation}\label{eq:id}
 k\partial U_i^1+U_i^2+U_i^3=\delta_i.
\end{equation}
For $d(i,j)\ge k$ take $f(v)=\min\{1,d(i,v)/k\}$. Its values lie
in $[0,1]$ and its difference across any edge is at most $1/k$.
Pairing the difference of the two identities \eqref{eq:id} with $f$
therefore yields
\[
 1\le\norm{U_i^1-U_j^1}_1+\norm{U_i^2-U_j^2}_1
 +\norm{U_i^3-U_j^3}_1=\norm{U_i-U_j}_1.
\]
By \eqref{eq:poi} and \eqref{eq:far},
\begin{equation}\label{eq:lb}
 \E_e\norm{U_i-U_j}_1\ge1/40.
\end{equation}

For the upper estimate, put $G_e=\{b\in B:b_e<L-1\}$. Translation
$b\mapsto b+\mathbf e_e$ is a bijection from $G_e$ onto
$\{b\in B:b_e>0\}$. Subtracting the two averages and using the
triangle inequality gives
\begin{equation}\label{eq:shift}
\begin{aligned}
 \norm{U_i-U_j}_1\le{}&
 \frac1{|B|}\sum_{b\in G_e}\norm{u_{(i,b)}-u_{(j,b+\mathbf e_e)}}_1\\
 &+\E_b\big[\mathbf1_{\{b_e=L-1\}}\norm{u_{(i,b)}}_1
    +\mathbf1_{\{b_e=0\}}\norm{u_{(j,b)}}_1\big].
\end{aligned}
\end{equation}
For an accepted forward move $\omega\to\omega'$, the first line's
summand is at most $1/k+\norm{y_\omega-y_{\omega'}}_1$, since the
first two blocks of $x$ have total change $1/k$. The squared
$y$-difference averaged over uniform forward instructions and uniform
initial states, counting rejections as zero, equals the full transition
average by pairing forward and backward moves. Thus by Cauchy--Schwarz
the first line on the right of \eqref{eq:shift}, averaged over $e$, is
at most $1/k+R/\sqrt{k}$.

For the second line, both $i$ and $j$ are marginally uniform under
uniform $e$, and $b$ is independently uniform. Each face event has
probability $1/L$. Moreover
$\norm{u_\omega}_1\le1+\norm{x_\omega-y_\omega}_1$ since
$\norm{x^3_\omega}_1=1$. By Cauchy--Schwarz and the triangle inequality
in scalar $L_2$, the second line averaged over $e$ is therefore at most
$2(1+R)/\sqrt L$. Combining with \eqref{eq:lb} gives
\[
 \frac1{40}\le\frac1k+\frac R{\sqrt k}+\frac{2(1+R)}k
 \le \frac3k+\frac{3R}{\sqrt k}.
\]
Since $k\ge240$, we have $R\ge\sqrt k/240$. Every admissible
constant $C$ in \eqref{eq:def} would yield a choice with $R\le3C$.
Consequently $N_2(X)\ge\sqrt k/720$. The logarithmic bound follows
from $\log n=\log21+2k\log41$.
\end{proof}

\paragraph{AI disclosure.}
Siyuan Li set the research goals and acceptance criteria.
OpenAI Codex with GPT models developed the proof and wrote this manuscript.
There has been no independent human verification.

\end{document}